\documentclass[11pt]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{formslemma}{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\ind}{\mathbf 1}
\newcommand{\E}{\mathbb E}
\newcommand{\calC}{\mathcal C}
\newcommand{\calL}{\mathcal L}
\newcommand{\lcm}{\operatorname{lcm}}
\newcommand{\tr}{^{\mathsf T}}
\newcommand{\Tr}{\operatorname{tr}}
\newcommand{\ph}{\varphi}
\title{Real Hadamard matrices at almost all multiples of sixteen}
\author{Patrick Farrell}
\date{}
\begin{document}
\begin{abstract}
We prove that almost every multiple of sixteen is a real Hadamard
order. We allow a factored symmetric Hadamard input in Farrell's row pairing.
A fourth moment of a matrix of divisibility conditions removes two
small prime weights. The factorization then permits a short interval
inverse theorem for the remaining product. We use the Riemann hypothesis
for Dirichlet $L$-functions \cite{GRH} in the form recorded in
\cite[Remark 3.10]{F}.
\end{abstract}
\maketitle

Write $H(v)$ for existence of a real Hadamard matrix of order $v$.
\begin{theorem}\label{main}
All but $o(x)$ odd $m\le x$ satisfy $H(16m)$. The number of
Hadamard orders divisible by $16$ up to $x$ is $x/16+o(x)$.
For each fixed $j\ge1$, all but $o_j(x/\log x)$ primes $P\le x$
with $\nu_2(P-1)=j$ satisfy
\[
 H\big(4\cdot 4^{\max(0,4-j)}P\big).
\]
In particular almost all primes satisfy $H(256P)$ and almost all
primes $P\equiv1\bmod16$ satisfy $H(4P)$.
\end{theorem}

Farrell \cite[Sections 3 to 5]{F} proves $H(64m)$ for almost all odd
$m$ and $H(16m)$ for a positive proportion, extending Young \cite{Y}.
The construction at $16m$ requires an extra prime $p$. Fixing $p$
in the replacement argument gives a first moment in the target $n$.
The upper sieve for the second moment does not determine the variance.
We keep an arbitrary bounded test function of $n$ during replacement.
In the remaining equation $w+p=2n-1$ we arrange for $w$ to have a
factor much shorter than the interval in which $w$ varies. This
permits a Fourier estimate for the weight on $w$ even at interval
length $X^\theta$ with $\theta$ arbitrarily small and fixed.

We use the generalized Riemann hypothesis (GRH) for Dirichlet
$L$-functions, now proved by Alp\"oge with a proof in Lean
\cite{GRH}. We also use the inverse theorem of Matom\"aki,
Radziwi\l\l, Shao, Tao and Ter\"av\"ainen (MRSTT)
\cite[Theorem 4.2(iii)]{M}. The linear forms estimate in
\cite[Lemma 3.7]{F} and its extension below use Theorem~1.1
of Ter\"av\"ainen's unrefereed preprint \cite{T}.
There is no Lean formalization of this note.

\section{The width}
Write $R(t,d)$ if there is a square $\{0,\pm1\}$ matrix $W$ of
order $td$ with $WW\tr=tI$ and $t$ column labels, each seen on
exactly one nonzero in each row. A label has $d$ columns by counting
nonzeros, since $W\tr W=tI$. At fixed $t$ widths add by direct sum.
Multiplying each class by a Hadamard matrix of order $d$ gives
only signs and multiplies the Gram matrix by $d$, proving $H(td)$
\cite[Lemma 2.1]{Y}.

\begin{lemma}\label{mat}
Let $u,v$ be odd, $v\ge2u>0$, $L=u+v$, $w=(q+1)L$, $n=w-u$.
Suppose $q\equiv3\bmod4$ and
\[
 q,\quad 2u-1,\quad 2v-1,\quad p=w-2u-1
\]
are primes. If there is a symmetric Hadamard matrix $J$ of order $L$,
then $R(4n,4\lcm(u,v))$.
\end{lemma}
\begin{proof}
We detail the change to \cite[Lemma 5.2]{F}. Put $d=\lcm(u,v)$ and
$a=w-2u\equiv2\bmod4$. Use Young's matrices $X_h,Y_h$ of order $4h$
from \cite[Lemma 3.2]{Y}. Their blocks are left and right quaternion
multiplications $L_x,R_x$ respectively, with $x$ symmetric in its two
block indices and perpendicular to $z=(j-k)/\sqrt2$. This includes
$X_1$ with $x=1+i+j+k$. Set $S=L_zR_z$, the signed permutation
taking $(1,i,j,k)$ to $(-1,i,k,j)$. For any two of the block
quaternions $x,y$, both $xz$ and $\bar y z$ are purely imaginary.
Thus $L_x S R_y\tr=L_{xz}R_{\bar y z}$ is symmetric since the two
multiplications are skew and commute. Take
\[
 H_L=J\otimes(X_1 S),\quad H_v=Y_v,\quad
 H_a=W_2\otimes Y_{a/2},\quad H_u=X_u,\qquad
 K_h=I_{d/h}\otimes H_h\quad(h=u,v),
\]
where $W_2$ is the Walsh matrix. We use $p=2(a/2)-1$ for $Y_{a/2}$.
This choice needs no prime $L-1$.

On block indices $(g,b,i)$ of sizes $q+1,L,d$ take $P$ acting by
$C\otimes H_L$ at fixed $i$, and $K$ acting by $K_v$ at fixed
$(g,b)$, with $C$ a skew Paley conference matrix for $q$.
The supports are disjoint. Each block of $PK\tr$ is
$C_{gg'}(H_L)_{bb'}(K_v)_{i'i}\tr$. Apart from $C_{gg'}$ this is a
symmetric block unchanged on interchanging the two index triples.
Thus $P+K$ has row Gram matrix $4(qL+v)I=4nI$.

Use disjoint point sets $A,B,E,F$ of sizes $a,a,u,u$,
each point carrying four labels. For one copy of $P+K$ divide
$A\cup E\cup F$ into $q+1$ groups of size $L$, with $E,F$ in the
first. List $L$ omissions of size $u$ per group. In the first list
use $E,F$ each $u$ times, then cyclic intervals on the remaining
$L-2u\ge u$ points. Elsewhere use all cyclic intervals of length $u$.
Each point occurs $u$ times. The complements within each group
decompose into $v$ bijections from positions to points by the
regular bipartite matching theorem. Label block column $(g,b,i)$
by the image of $b$ under the bijection indexed by $i$ within its
copy of $H_v$, appending the inner coordinate. A row sees all
other groups through $P$ and just the prescribed complement through
$K$. Repeat with $B$ replacing $A$.

For the remaining rows use
$\left(\begin{smallmatrix}U&V\\ V\tr&-U\tr\end{smallmatrix}\right)$
on two copies of block indices of sizes $a,d$, where $U$ acts by
$H_a$ on the first index and $V$ by $K_u$ on the second. They commute
by left and right multiplication, so the Gram matrix is $4nI$.
After deleting the $E,F$ omissions the lists on $A,B$ are
$u$-regular. Decompose each into $u$ bijections and label the left
and right halves respectively as above, using the copy positions in
$K_u$. Top rows see $A$ plus one listed subset of $B$, and bottom
rows see $B$ plus one listed subset of $A$. Every list position
has $4d$ rows in each construction. In the direct sum pair each
such row with its complementary omission on the corresponding large
side. Pair $E$ omissions with $F$ omissions on opposite sides.
Paired rows have disjoint support. Sums and differences give
one sign per label and Gram matrix $8nI$
on $8d(w+a)=16dn$ rows. Each block of four columns in a row is
full or zero, and exactly one block per point is full. Multiplying
successive column pairs in each block by $W_2/2$ and merging their
labels halves the Gram matrix and leaves one sign per merged label,
since $(x,y)$ becomes $((x+y)/2,(x-y)/2)$.
\end{proof}

Fix $0<\theta<1/100$, put $\calL=\log X$, $Y=X^\theta$,
$Q=X/Y$, and let $D$ be the least power of two at least $\calL$.
Set $B=(Y/D)^{1/2}$. All implied constants may depend on $\theta$.
\begin{proposition}\label{width}
For any fixed $E>0$, all but $O_{\theta,E}(X\calL^{-E})$ odd
$n\in[X,2X]$ admit an odd $d\le32Y^2$ with $R(4n,4d)$.
\end{proposition}

Take $L=Dbc$ with $B<b<2B$, $7B<c<8B$. Thus $7Y<L<16Y$.
Young's symmetric order theorem \cite[Theorem 1.1]{YS} supplies $J$
since $2^{3\log^*(16Y)+O(1)}=o(D)$ and tensoring with $W_2$
preserves symmetry. Write
$\lambda(m)=(\log m)\ind_{m\ {\rm prime}}$ for $m>1$, zero otherwise.
Choose fixed smooth nonnegative functions $f,g,k$ supported in
$(1,2),(7,8),(1/100,1)$, respectively, with $f,g$ of positive
integral and $k=1$ on $[1/20,1/2]$. Give $(b,c,q)$ weight
\[
 a(b,c,q)=\lambda(b) f(b/B) g(c/B)\lambda(q)
 k((q+1)/Q)\ind_{q\equiv3\bmod4}.
\]
Set $w=Dbc(q+1)$, $u=w-n$, $v=L-u$, $p=2n-1-w$ and
$I=[Y/2,2Y]$. Define
\[
 T_A(n)=\sum_{b,c,q} a(b,c,q)\lambda(p)\ind_I(u) A_L(u),
 \qquad A_L(u)=\lambda(2u-1)\lambda(2L-2u-1).
\]
For odd $n$ the two parameters $u,v$ are odd. A positive summand
gives Lemma~\ref{mat}, since $v\ge 2u$ and $uv\le32Y^2$.

\section{Removal of the two small prime weights}
Let $\calC_z(m)=\prod_{\ell\le z}(1-1/\ell)^{-1}\ind_{\ell\nmid m}$
over primes and define $A^z$ by replacing both $\lambda$ in $A$ by
$\calC_z$. In products over $\ell$ we always mean primes.

\begin{formslemma}[Linear forms at a larger cutoff]\label{forms}
Let $\mathcal P\subset\mathbb R^9$ be a fixed bounded rational
polytope and $\psi_1,\ldots,\psi_{32}$ fixed integral affine forms
with nonzero, pairwise nonproportional linear parts. Suppose each
form is odd on $\mathbb Z^9$ and has values $\asymp Y$ on
$Y\mathcal P$. Fix $Z,A>0$, put $z=(\log X)^Z$ and take each
$f_i$ to be $\lambda$ or $\calC_z$. For primes $\ell\le z$ let
$J_\ell$ contain all indices, and for $\ell>z$ let it contain just
those with $f_i=\lambda$. Put
\[
 \beta_\ell=\E_{t\in\mathbb F_\ell^9}
 \prod_{i\in J_\ell}\frac{\ind_{\psi_i(t)\ne0}}{1-1/\ell}.
\]
Then
\[
 \sum_{t\in Y\mathcal P\cap\mathbb Z^9}\prod_{i=1}^{32} f_i(\psi_i(t))
 =2^{32}\operatorname{vol}(Y\mathcal P)\prod_{\ell>2}\beta_\ell
 +O_{Z,A}\big(Y^9(\log Y)^{-A}\big).
\]
\end{formslemma}
\begin{proof}
We extend the cutoff $(\log Y)^{14}$ in \cite[Lemma 3.7]{F}.
In the notation of that proof take $k=31$ and $D=2$ with all
residue classes. This modulus is independent of the dyadic factor
in $L=Dbc$. Replacing $\lambda$ by the von Mangoldt function
$\Lambda$ costs $O(Y^{9-1/2}(\log Y)^{O(1)})$, since each proper
prime power occurs at $O(Y^8)$ points on any one form.

Let $b_0$ count the interval conditions defining the polytope
and its bounding box as in \cite[Lemma 3.7]{F}. Choose
$B'>A+b_0+40$ and then $C=C(Z,A)$ with
\[
 C>\max\{Z+1,A+1,2^{33}(B'+1)\},\qquad R=(\log Y)^C.
\]
Since $\log Y=\theta\log X$ with $\theta$ fixed, we have
$z\le R\le\exp((\log V)^{1/10})$ for $V\asymp Y$ and large $X$.
Apply \cite[Theorem 1.1]{T} on $(V,2V]$ with $\varepsilon=1/8$.
GRH excludes an exceptional zero at this level, so for some $c>0$
\[
 \|\Lambda-\calC_R\|_{U^{31}(V,2V]}
 \ll R^{-2^{-33}}+\exp(-(\log V)^c)\ll(\log Y)^{-B'}.
\]
The transfer in the proof of \cite[Lemma 3.7]{F} now replaces each
$\Lambda$ by $\calC_R$. Indeed the Fourier expansion of the region
costs at most $O((\log Y)^{b_0+9})$ in coefficient mass. The
31 Cauchy steps bound each phase average by the displayed norm
times the other 31 supremum bounds, each $O(\log Y)$ by Mertens'
estimate for the model weights and trivially for $\Lambda$.
Thus the total error is $O(Y^9(\log Y)^{b_0+40-B'})$.

For $2<\ell\le R$ let $\rho_\ell$ be the fraction of residues on
which at least one form indexed by $J_\ell$ vanishes. Use the two
Bonferroni truncations at $K=\lfloor(\log\log Y)^2\rfloor$ and
$K+1$. Each term has modulus at most $2R^{K+1}=Y^{o(1)}$, and
there are $Y^{o(1)}$ terms. Counting complete residue boxes by the
Chinese remainder theorem costs $O(Y^{8+o(1)})$ in total at the
boundary. Since $\sum_{2<\ell\le R}\rho_\ell=O(\log\log R)$, the
two truncations of the independent product differ by at most
\[
 \frac{\big(\sum_{2<\ell\le R}\rho_\ell\big)^{K+1}}{(K+1)!},
\]
which saves every fixed log power even after the normalization
$O((\log R)^{32})$. At two all forms are odd, giving $2^{32}$.
At each odd prime the normalized survival factor is $\beta_\ell$.
For all sufficiently large primes pairwise independence gives
$\beta_\ell=1+O(\ell^{-2})$ uniformly in the choice of indices.
The tail beyond $R$ is therefore $1+O(1/R)$, which gives the result.
\end{proof}

\begin{lemma}\label{replace}
For any fixed $A_0>0$, some fixed $Z$ and $z=\calL^Z$ give
\[
 \sum_{X\le n\le2X}|T_A(n)-T_{A^z}(n)|
 \ll XY\calL^{-A_0}.
\]
\end{lemma}
\begin{proof}
Put $D_L(u)=\ind_I(u)(A_L(u)-A^z_L(u))$ and test the difference
against any real $|F(n)|\le1$ supported on $[X,2X]$.
Write $G(y)=\lambda(y-1)$ restricted to $[X/2,3X]$. Gather the
weights $a$ at fixed $L,w$. Their sum of squares is $\ll X\calL^{O(1)}$,
since there are $O(X/L)$ multiples of each $L$ and a weight is at most
$O(\calL^2\tau(L))$. Here $\tau$ counts divisors and $\tau_k$
counts ordered factorizations into $k$ positive factors. We use
$\sum_{m\le t}\tau(m)^j\ll_j t(1+\log t)^{2^j}$ for fixed positive
integers $j$, by $\tau^j\le \tau_{2^j}$ and harmonic summation.
By Cauchy's inequality it suffices to save any prescribed log power in
\[
 \sum_{7Y\le L\le16Y}\ \sum_{\substack{X\le w\le3X\\L\mid w}}
 \left|\sum_u D_L(u)F(w-u)G(w-2u)\right|^2
 \ll XY^2\calL^{-A_1}.
\]
We enlarged the outer sum of squares to all $L$ in range and all
their multiples $w$, irrespective of the original prime conditions.

Expand with $u,u+h$ and set $r=w-u$, $y=w-2u$.
The result is a sum over $|h|\le2Y$ of bilinear forms on
$F(r)F(r-h)$ and $G(y)G(y-2h)$ with matrix
\[
 M_h(r,y)=\ind_{[X,3X]}(2r-y)
 \sum_{\substack{7Y\le L\le16Y\\ L\mid 2r-y}}
 D_L(r-y)D_L(r-y+h).
\]
It suffices, for arbitrarily prescribed $A_2$, to prove
\begin{equation}\label{trace}
 \sum_h\Tr((M_h M_h\tr)^2)\ll XY^4\calL^{-A_2}.
\end{equation}
Indeed partition the rows into intervals of length $\lceil Y\rceil$.
Each resulting matrix $M$ uses $O(Y)$ columns. Its contribution is
$\ll Y\calL^2\Tr((MM\tr)^2)^{1/4}$ by the singular value bound.
The traces sum to at most the full trace for each $h$, since it sums
squared row inner products. There are $O(X)$ pieces over all $h$,
so H\"older bounds the square sum by
$O(Y\calL^2 X^{3/4}(XY^4\calL^{-A_2})^{1/4})$.

In the trace use rows $r,r+i_0$ and columns $y,y+j_0$.
Write $u=r-y$, $w=2r-y$. At the four corners $e=(i,j)\in\{0,1\}^2$
the arguments are $u_e=u+i i_0-j j_0$ and
$w_e=w+2i i_0-j j_0$. Both differences $i_0,j_0$ are $O(Y)$.
For fixed $h,i_0,j_0,(L_e)$ the sum over $w$ is independent of $u$.
It is at most $O(X/m)$ with $m=\lcm_e L_e\le(16Y)^4<X$,
and vanishes unless the congruences $L_e\mid w_e$ are compatible.
Thus the left side of \eqref{trace} divided by $XY^4$ is bounded by
a constant times the normalized sum over these seven parameters
(each in its indicated range, with $|h|,|i_0|,|j_0|\le 2Y$) of
\[
 W|\Gamma|,\qquad W=\frac{Y^4}m\ind_{\rm compatible},\qquad
 \Gamma=\frac1Y\sum_u\prod_e D_{L_e}(u_e)D_{L_e}(u_e+h).
\]
Here normalized means division by $Y^7$.

The normalized $7/6$ moment of $W$ is $\ll\calL^{O(1)}$.
Indeed put $g_*=\max_{e\ne e'}(L_e,L_{e'})$. Comparing prime
exponents gives
$Y^4/m\le\prod_e L_e/m\le\prod_{e<e'}(L_e,L_{e'})\le g_*^6$.
Compatibility at a maximizing pair forces
$g_*\mid 2(i-i')i_0-(j-j')j_0$. A coefficient has absolute value
one or two, saving a factor $O(1/g_*)$ since $g_*\le16Y$.
This absorbs $(Y^4/m)^{1/6}$. Grouping the four divisors by $m$
gives the remaining bound
$\ll\sum_{m\le(16Y)^4}\tau(m)^4/m\ll\calL^{O(1)}$.

The normalized second moment of $\Gamma$ is
$\ll 1/z+O_A((\log Y)^{-A})$ for every fixed $A$.
On squaring, use independent $u,u'$ and the eight shifts
$i i_0-j j_0+\epsilon h$ for $i,j,\epsilon\in\{0,1\}$.
For each shifted variable $t$ the forms are $2t-1,2L_{ij}-2t-1$.
These 32 linear parts are pairwise nonproportional, as seen from
the $u,u'$ coordinates, the $L_{ij}$ coordinates and the shifts.
The range is a fixed dilated rational polytope in nine variables
and all values are odd and $\asymp Y$. Apply Lemma~\ref{forms}
to each term of the expansion with normalization $Y^{-9}$.
All terms have identical local factors through $z$ and bounded
products there. Beyond $z$ their products are $1+O(1/z)$ by pairwise
independence modulo sufficiently large primes. The common term cancels
by the signs. This proves the moment bound. Since
$|\Gamma|\ll\calL^{O(1)}$ with absolute exponent, H\"older with
exponents $7/6,7$ now gives \eqref{trace} on taking $Z,A$ sufficiently
large. This proves the lemma.
\end{proof}

\section{Short sums of the factored product}
Put $H=\lfloor Y/4\rfloor$. We use $\calL^{O(1)}$ for a fixed
power of $\log X$, with exponents allowed to depend on fixed parameters.
Let $R(w)$ be the sum of $a(b,c,q)$ at $Dbc(q+1)=w$, possibly
restricted to specified classes of $b,c,q$ at a common modulus
$\le\calL^K$. Here and below $K$ is arbitrary and fixed. Set
\[
 C_0=\frac1{2D}\int_0^\infty f(t)\frac{dt}t
                   \int_0^\infty g(t)\frac{dt}t .
\]
For local probabilities at a modulus $m$, take $b,c,q$ independently
modulo $[4,m]$, with $b,q$ uniform among units, $q$ further restricted
to $3\bmod4$, and $c$ uniform without restriction. Square brackets
denote least common multiple.

\begin{lemma}\label{twist}
Let $a_*(r)$ be $R(r)$ or $\lambda(r)$, further restricted to one
residue class modulo $m\le\calL^K$. In the first case let $\kappa$
be $C_0$ times the probability of all imposed conditions, including
that on $Dbc(q+1)$, at a common multiple of the moduli. In the
second case take $\kappa=1/\ph(m)$ on reduced classes and zero
otherwise. For any fixed real $T$, $|T|\le X^3$, and any $A>0$,
outside a set of $x\in[X,2X]$ of measure $\ll X\calL^{-A}$,
\begin{equation}\label{tw}
 \sup_{J\subset(x,x+10H]}
 \left|\sum_{r\in J}a_*(r)r^{-iT}
          -\kappa\int_J t^{-iT}\,dt\right|\ll H\calL^{-A},
\end{equation}
where $J$ ranges over intervals. The exceptional set may depend
on $T$. The bound for its measure is uniform in $T$.
\end{lemma}
\begin{proof}
For $\lambda$ insert a fixed smooth compact cutoff in $r/X$ equal
to one on $[0.9,2.2]$ and supported in $(1/2,3)$. For $R$ split
into classes of $b,c,q$ modulo the common multiple including four,
of size $\calL^{O(1)}$. Ignore nonunit prime classes, which contribute
nothing. It suffices to treat a single triple of classes with
arbitrarily large savings.

Use the signed measure $\mu$ consisting of the weighted atoms minus
their continuous model. The model replaces a prime weight in a
specified reduced class modulo $l$ by $dt/\ph(l)$ and the $c$ sum in
a class by $dt/l$, keeping all cutoffs and taking the image under
the product map. In the $q$ integral use the variable $q+1$.
For $0.9X\le r\le2.2X$ the model has density $\kappa$ after summing
classes. Indeed $k(r/(DbcQ))=1$ there, the Jacobian for $q+1$ is
$1/(Dbc)$, and the restriction on $q$ modulo four costs $1/2$.

Write $E(\xi)=\int r^{-1-i\xi}\,d\mu(r)$. For $|\xi|\le\calL^M$
and every fixed $M$ we have $E(\xi)\ll X^{-\theta/10}$ by partial
summation with the prime number theorem in progressions under GRH
and ordinary sum to integral comparison for $c$. The shift by one
in $q$ has no effect on these estimates. We claim for every $A'>0$
and $U\ge X/H$ that
\begin{equation}\label{energy}
 \int_{|\xi-T|\le U}|E(\xi)|^2\,d\xi
 \ll_{A'} (UH/X)\calL^{-A'} .
\end{equation}

Here are the details at higher frequencies. For a fixed smooth
compactly supported $\psi$ on $(0,\infty)$ and $V=B$ or $X$,
in a reduced class modulo $l\le\calL^{O(1)}$ the sum
\[
 \sum_{r\equiv a\bmod l}\lambda(r)\psi(r/V)r^{-1-i\xi}
 \ll_N (1+|\xi|)^{-N}+V^{-1/2}\calL^{O(1)}
 \qquad (|\xi|\le X^6)
\]
for every fixed $N$. We prove this estimate for both scales and
the stated frequency range by the method of \cite[Remark 3.10]{F}.
Prime powers cost $O(V^{-1/2}\calL^2)$.
For the von Mangoldt sum use character orthogonality and integrate
$\widehat\psi(s)V^s(-L'/L)(1+i\xi+s,\chi)$ with
$\widehat\psi(s)=\int_0^\infty\psi(t)t^{s-1}\,dt$.
Move from $\Re s=1/\calL$ to $-1/2+1/\calL$.
The principal pole gives the rapidly decreasing term. The local
partial fraction formula bounds the logarithmic derivative on
the new line by $O(\calL\log(l(3+|\xi+\Im s|)))$ up to an additional
$O(\calL^2)$, since the zeros lie at distance at least $1/\calL$.
Rapid decay justifies the shift.

For the product apply this estimate to $b$. The remaining polynomial
is supported at scale $X/B$ with coefficients before division by
the index bounded by $O(\calL\tau(r))$, since $r=Dc(q+1)$.
The Dirichlet polynomial mean value theorem
\cite[Theorem 3.5]{F}
gives squared integral $\ll(1+UB/X)\calL^{O(1)}$ on any interval
of length $2U$. For $\lambda$ alone use the same argument with
$V=X$ and remaining polynomial one, of squared integral $2U$.
The continuous transforms decay rapidly by the smooth factor.
For $\calL^M<|\xi|\le X^6$ take $M$ sufficiently large for the
desired saving. For the rapidly decreasing terms integrate
$(1+|\xi|)^{-2N}$ over $|\xi|>\calL^M$, bounding the other
polynomial trivially by $\calL^{O(1)}$. The squared power terms cost
$\ll(B^{-1}+U/X)\calL^{O(1)}$ for the product and
$\ll (U/X)\calL^{O(1)}$ for $\lambda$, sufficient since
$U\ge X/H$ and $B,H$ grow faster than every fixed log power.
The low range was already bounded. For $U>X^5$ the mean value
theorem on the full polynomial gives
$\ll(1+U/X)\calL^{O(1)}$ using the divisor moment bound
(the product has at most $\tau(r)^2$ representations).
This proves \eqref{energy}.

For clarity, Mellin inversion for
$\int_{(x,x+h]} r^{-iT}d\mu(r)$, $0\le h\le10H$, has integrand
\[
 E(T+t)\frac{(x+h)^{1+it}-x^{1+it}}{1+it}\,\frac{dt}{2\pi}.
\]
For $|t|\le X/H$ write the quotient as
$\int_0^h(x+v)^{it}\,dv$. Plancherel in $\log(x+v)$ and the triangle
inequality give $L^2(dx)$ norm
$\ll H\sqrt X\,\calL^{-A'/2}$ by \eqref{energy}. On dyadic bands
$U<|t|\le2U$ above this cutoff split the two endpoints and use
Plancherel on each. The bound is
$\ll X^{3/2}U^{-1}(UH/X)^{1/2}\calL^{-A'/2}$, summable with the same
total bound. This also gives convergence in $L^2$ of the truncated
inversion, which agrees almost everywhere with interval counting by
Perron inversion. Apply Chebyshev on a grid of spacing at most
$H\calL^{-A-2}$ in $h$, both for $T$ and zero, taking $A'$ sufficiently
large. Nonnegativity and the untwisted estimates on grid cells control
the endpoints between grid points. Subtraction gives \eqref{tw}.
\end{proof}

\begin{lemma}\label{minor}
Given $A,K>0$, some $C=C(A,K,\theta)$ has the following property.
Outside a set of $x\in[X,2X]$ of measure $\ll X\calL^{-A}$,
\[
 \left|\sum_{x<w\le x+H} R(w)e(\alpha w)\right|
 \le H\calL^{-A},\qquad e(t)=\exp(2\pi i t),
\]
unless $\|\alpha-a/l\|\le\calL^C/H$ for some $1\le l\le\calL^C$.
\end{lemma}
\begin{proof}
We spell out the use of the abelian type II inverse theorem
\cite[Definition 4.1 and Theorem 4.2(iii)]{M}. The sequence $R$
is a Dirichlet convolution of the $b$ weight and the weight on
$Dc(q+1)$. The first is supported on $[B,2B]$, with
$B\ge X^{\theta/3}$ and $H/(2B)\gg X^{\theta/3}$. Each sequence
has sums of second and fourth powers through $V$ bounded by
$V\calL^{O(1)}$ by the divisor moment bound and the support.
Thus for $\delta=\calL^{-A'}$ with $A'$ sufficiently large they
meet the theorem's moment requirements with bounds $V/\delta$
for the second and $V/\delta^2$ for the fourth.

If the assertion fails on measure at least $X\calL^{-A}$, choose
one offending frequency $\alpha_x$ per interval (one per integer
part of $x$, since $H$ is integral). Apply that theorem on the
circle with mean zero function $e(t)$ and phase $\alpha_x w$.
The ordinary sum is bounded by the maximal sum used there.
The alternative $H\ll\delta^{-O(1)}2B$ is impossible. Hence
on a subset of measure at least $X\calL^{-C_1}$ there is a
\emph{common} $|T|\ll\calL^{C_1}(X/H)^2\le X^3$ such that
$e(\alpha_x w)w^{-iT}$ has total variation norm at most
$\calL^{C_1}$ summed over classes of some modulus $q_0\le\calL^{C_1}$.
The norm includes the supremum on each class. Here $C_1$ is
independent of our choice of arc cutoff $C$.

Apply Lemma~\ref{twist} with $-T$ and zero on all those classes,
with savings exceeding $10(C_1+A+1)$, discarding less than half
this subset. Abel summation in each class modulo $q_0$ requires
only sums of $R(w)w^{iT}$ over intervals in that class.
Thus we need no bound for MRSTT's maximal sums over arbitrary
progressions. Abel summation bounds the offending sum by
\[
 O\left(\calL^{C_1}\min(H,X/|T|)+H\calL^{-A-2}\right)
\]
by integrating $t^{iT}$, since the class densities are bounded.
Thus $|T|\ll\calL^{C_1+A+2}X/H$. The variation of $w^{iT}$ on the
whole interval is then $\ll\calL^{C_1+A+2}$. Consequently $e(\alpha_x w)$
has variation norm $\ll\calL^{2C_1+A+2}$ summed over the classes.
On each step $q_0$ its change has size $\gg\|q_0\alpha_x\|$ and there
are at least $H-q_0$ such steps in total. This contradicts the
excluded arcs once $C$ is large enough.
\end{proof}

\section{The local convolution}
Write $s=2n-1$. For real $x$ put
\[
 N_x=(x,x+H],\quad U_x=(x+5H,x+6H],\quad V_x=(x-8H,x-2H].
\]
For $n\in N_x$, $w\in U_x$ we have $w-n\in I$ and $s-w\in V_x$
for large $X$. For an odd squarefree $d\le\calL^K$ and a triple
$\gamma=(b_0,c_0,q_0)\bmod d$ with $(b_0q_0,d)=1$, let
$R_\gamma$ impose these classes and put $w_0=Db_0c_0(q_0+1)$.
Write $c_l(s)=\sum_{a\bmod l,\ (a,l)=1}e(as/l)$ and
\[
 \sigma_\ell(s)=1-\frac{c_\ell(s)}{(\ell-1)^2}\quad(\ell>2),
 \qquad \mathfrak S(s)=2\prod_{\ell>2}\sigma_\ell(s).
\]

\begin{lemma}\label{conv}
For fixed $A,K>0$, except for $\ll X\calL^{-A}$ integers
$n\in[X,2X]$, there is a common $x$ with $n\in N_x$ such that
simultaneously for all these $d,\gamma$,
\begin{align}
 \sum_{w\in U_x} R_\gamma(w)\lambda(s-w)
 &=HC_0\,\mathfrak S(s)\,
 \frac{1}{d\ph(d)^2}
 \prod_{\ell\mid d}
 \frac{\ind_{\ell\nmid s-w_0}}{(1-1/\ell)\sigma_\ell(s)}
 +O(H\calL^{-A}).\label{classes}
\end{align}
\end{lemma}
\begin{proof}
Work on $X+10H\le x\le 2X-10H$. Integrate the Fourier sums of
$R_\gamma$ on $U_x$ and $\lambda$ on $V_x$, both with positive
phase, against $e(-s\alpha)$ on the circle. Take major arcs
$|\alpha-a/l|\le M/H$ at reduced fractions of denominator
$l\le R_0$, with $R_0=\calL^C$, $M=\calL^{C'}$. Both exponents
are fixed, with $C'$ chosen last, much larger than $C$. The arcs
are disjoint for large $X$.

On the complement, Lemma~\ref{minor} with any desired saving $B_1$
applies on taking $C$ sufficiently large, outside measure
$\ll X\calL^{-B_1}$. By Parseval the sum over $n\in N_x$ of the
squared minor arc errors is at most
\[
 H^2\calL^{-2B_1}\sum_{p\in V_x}\lambda(p)^2
 \ll H^3\calL^{2-2B_1}.
\]
We may choose $B_1$ after $A,K$ to cover all $\ll\calL^{4K+1}$
choices of classes, by Chebyshev and the union bound.

On a major arc write $\alpha=a/l+\beta$. For $J=U_x,V_x$ put
$I_J(\beta)=\int_J e(\beta t)\,dt$. By Lemma~\ref{twist} at zero
and partial summation the respective sums equal
\[
 \frac{C_0}{d\ph(d)^2}\,
 \E_\gamma e(aDbc(q+1)/l)\ I_{U_x}(\beta),
 \qquad
 \frac{\mu(l)}{\ph(l)} I_{V_x}(\beta)
\]
up to $O(H\calL^{-B_2})$ for arbitrary $B_2$, with $\mu$ the
M\"obius function and $\E_\gamma$ conditional on $\gamma$.
Indeed the sums of the class masses are the displayed coefficients,
and partial summation costs $O(1+M)$. There are only fixed log powers
of classes, so we may also prescribe any log saving in the exceptional
measure in $x$. Choose $B_2$ after $C,C'$ to absorb the total arc
length $O(R_0^2 M/H)$ and the other factor $O(H)$.
We can extend the $\beta$ integral in each main term to the real
line at total cost $O(R_0^2 H/M)$ by the bound
$|I_J(\beta)|\ll\min(H,1/|\beta|)$. The resulting integral including
$e(-s\beta)$ is $H$ by real convolution, since $s-U_x\subset V_x$.

The sum over numerators at a squarefree $l$ thus contributes
\[
 \frac{\mu(l)}{\ph(l)}\E_\gamma c_l(Dbc(q+1)-s).
\]
This is multiplicative in $l$. At two its value is one. At odd
$\ell\mid d$ it is $-c_\ell(w_0-s)/(\ell-1)$. Otherwise each
primitive additive character on $Dbc(q+1)$ has mean $1/(\ell-1)$,
since averaging over $c$ gives zero unless $q=-1$. Thus the term is
$-c_\ell(s)/(\ell-1)^2$. Including the constant term at each prime
gives precisely the factors of \eqref{classes}.

To bound the omitted tail, write $l=jk$ with $j\mid2d$, $(k,2d)=1$.
The factors at $j$ are at most one in absolute value. The absolute
tail is bounded by
\[
 \tau(2d)\sum_{k>R_0/(2d)}\frac{|c_k(s)|}{\ph(k)^2}.
\]
The mean of $|c_k(2n-1)|$ over $X\le n\le2X$ is $O(\tau(k))$
even for $k>X$, by $|c_k(s)|\le\sum_{r\mid(k,s)}r$ and counting
multiples of $r\le4X$. Since
$\sum_k k^{1/2}\tau(k)/\ph(k)^2<\infty$, increasing $C$ makes the
mean tail smaller than any prescribed log power, uniformly using
$d\le\calL^K$ in this bound. Apply Markov's inequality.
Finally choose $C'$ large enough for the integral tails.
The excluded pairs $(x,n)$ with $n\in N_x$ have total measure
$\ll XH\calL^{-A}$ in Lebesgue times counting measure, after
increasing the savings above. Apart from $O(H)$ endpoint integers
each $n$ has $H$ possible measure of $x$. This proves the lemma.
\end{proof}

\section{Survival of the two small forms}
For each odd prime $\ell$ use the local distribution of $b,c,q$
conditioned on $w\ne s\bmod\ell$. Its unconditioned probability
of passing this test is $(1-1/\ell)\sigma_\ell(s)$, by the same
character calculation. Hence \eqref{classes} gives, after division
of its main term by $HC_0\mathfrak S(s)$, exactly the independent
conditional distribution at the primes of $d$.

Let $\rho_\ell$ denote the conditional probability that either
$2u-1=2(q+1)L-2n-1$ or $2v-1=2n-2qL-1$ vanishes.
We have $\rho_\ell<1$. At three choose $q=1$ and $L=0$ if
$3\mid n$, $L=1$ otherwise. At larger primes take $q=1$ and avoid
at most three values of $L$, possible since $c$ is unrestricted.
Also
\[
 \rho_\ell\le \frac2\ell+O\left(\frac1{\ell^2}
                      +\frac{\ind_{\ell\mid 2n+1}}{\ell}\right).
\]
Indeed $qL$ is uniform, and $(q+1)L$ is uniform except when $q=-1$.
The conditioning divides by $1+O(1/\ell)$. In particular
$\rho_\ell\ll1/\ell$ and $1-\rho_\ell$ is bounded below uniformly.
Mertens' estimate and the values of $c_\ell(s)$ give
\begin{equation}\label{local}
 \mathfrak S(s)\prod_{2<\ell\le z}(1-\rho_\ell)
 \gg (\log z)^{-2}
 \exp\left(-C_2\sum_{\substack{\ell>2\\\ell\mid(2n-1)(2n+1)}}1/\ell\right).
\end{equation}

\begin{proof}[Proof of Proposition~\ref{width}]
Use Lemma~\ref{replace} with $A_0=E+5$ and fix its $Z$.
We recall the lower sieve of \cite[Section 5]{F} to specify the
level needed in Lemma~\ref{conv}. Partition the odd primes up to $z$
into nonempty bands $(z^{2^{-i-1}},z^{2^{-i}}]$, $i\ge0$.
In each band $\sum\rho_\ell\le C_3$ and the probability of
survival is at least $c_3>0$ by Mertens' estimate.
Let $N_i$ count the failed primes in band $i$, $k_i=2(k_0'+i)$
with $k_0'$ a large fixed integer, and
$U_i=\sum_{j=0}^{k_i}(-1)^j\binom{N_i}{j}$.
The indicator of no failures is bounded below by
\[
 \prod_i U_i-\sum_i\binom{N_i}{k_i+1}\prod_{j\ne i} U_j .
\]
Indeed $0\le\ind_{N_i=0}\le U_i$ and the difference is at most
$\binom{N_i}{k_i+1}$ by Bonferroni, so telescope.
In the independent model $\E U_i\ge c_3$ and the expectation of
the binomial error is $\le C_3^{k_i+1}/(k_i+1)!$.
Choose $k_0'$ so these errors sum to at most $c_3/2$.
The expected lower bound is then at least
$\frac12\prod_{\ell}(1-\rho_\ell)$ over the sieved primes.

Each squarefree product of primes in the expansion occurs with
coefficient of modulus at most one, since its band counts identify
the term. Its size is at most
$z^{\sum_{i\ge0}(k_i+1)2^{-i}}\le\calL^K$ for fixed $K$.
Apply \eqref{classes} to all required triples of classes for this
$K$, with $A>4K+E+20$. The same $x$ works for every term. For odd
$n$ both forms are odd and their two model normalizations have
product $\asymp(\log z)^2$. Restricting the nonnegative model sum
to $U_x$ before applying the lower sieve, we obtain by \eqref{local}
\[
 T_{A^z}(n)\ge c_4\frac{Y}{D}\exp\left(
 -C_2\sum_{\substack{\ell>2\\\ell\mid(2n-1)(2n+1)}}1/\ell\right)
 -O(Y\calL^{-10})
\]
with $c_4>0$. The primes up to $\calL$ contribute at most
$\log\log\calL+O(1)$ to the reciprocal sum by Mertens' estimate.
The product $(2n-1)(2n+1)$ has $O(\calL)$ distinct prime factors,
so those above $\calL$ contribute $O(1)$. Thus the exponential
is at least $\calL^{-1}$ for all sufficiently large $X$, uniformly
in $n$. Outside the exceptions in Lemma~\ref{conv} we therefore
have $T_{A^z}(n)\gg Y\calL^{-2}$. By Lemma~\ref{replace} at most
$O(X\calL^{-E-3})$ of these odd $n$ have $T_A(n)=0$.
\end{proof}

\section{Filling the width and passing to primes}
\begin{proof}[Proof of Theorem~\ref{main}]
For fixed $\theta$ take primes
\[
 \mathcal P=\{x^{3\theta}\le r\le x^{1/10}:\
       r\equiv1\bmod64,\ H(4r)\}.
\]
By \cite[Theorem 4.1]{F}, the prime number theorem in progressions
and partial summation,
\[
 S=\sum_{r\in\mathcal P}\frac1r
   =\frac{\log(1/(30\theta))}{\ph(64)}+o_\theta(1).
\]
Indeed the relative error for the excluded primes is uniformly
$o(1)$ above the lower endpoint. Since $S$ stays bounded as $x$
grows at fixed $\theta$, we need a positive relative density of
primes $r$ with $H(4r)$. Theorem~4.1 of \cite{F} supplies this
by giving $H(4r)$ for almost all primes $r\equiv1\bmod64$.
We let $x$ grow first and only then let $\theta$ decrease.

Call an odd $n\le x$ good if $R(4n,4d)$ holds for some odd
$d\le32x^{2\theta}$. By Proposition~\ref{width} and dyadic summation
the bad odd $n\le N$ number $O_\theta(N/(\log x)^3)$ uniformly
for $x^{4/5}\le N\le x$ (take $E=3$ and discard $n\le\sqrt N$ first).
By \cite[Lemma 2.2]{Y} there is also a dyadic
width $d_0\le(\log\log(4x))^{o(1)}$ at weight $4n$.
For every $r\in\mathcal P$ and good $n$ we have $r\ge dd_0$.
Solve $4di\equiv4r\bmod d_0$ with $0\le i<d_0$, possible since
$(4d,d_0)\mid4$. Thus $4r$ is a nonnegative combination of the
two widths. Filling gives $H(16rn)$.

Among odd $m\le x$, $W_m=\sum_{r\in\mathcal P}\ind_{r\mid m}$
has mean $S+o(1)$ and variance at most $S+o(1)$ by counting single
and double divisibilities, with total rounding error
$O(|\mathcal P|^2/x)$ in the second moment. The number of pairs
$(m,r)$ with $r\mid m$ and $m/r$ bad is
\begin{equation}\label{badpairs}
 \ll_\theta\sum_{r\in\mathcal P}\frac{x}{r(\log x)^3}
 =O_\theta\big(xS/(\log x)^3\big).
\end{equation}
By Chebyshev at $S/2$ and counting bad pairs the proportion
of failures is at most $4/S+o_\theta(1)$. Let $\theta$ tend
to zero. Doubling handles any fixed valuation of the multiplier,
and multiples with valuation at least $J$ have proportion $O(2^{-J})$.

For primes we adapt the exceptional cofactor argument of
\cite[Section 4]{F}, since density one alone does not pass to
predecessors. Fix $A=2^j$, $j\ge1$, and take primes $P=Am+1\le x$
with $m$ odd. Divisibility of $m$ by an odd $d$ selects one reduced
class modulo $2Ad$. For $d=1$, a single $r$ or a product of two
distinct $r$ in $\mathcal P$, the count is
$\operatorname{Li}(x)/(\ph(2A)\ph(d))+O_A(\sqrt x\log^2 x)$ by GRH.
There are $O(x^{1/5})$ such moduli. Hence the mean and variance
bounds for $W_m$ still hold, with $1/(r-1)$ replacing $1/r$,
a total change $o_\theta(1)$.

The bound \eqref{badpairs} is $o_{\theta,A}(x/\log x)$ even
before restricting to prime predecessors. Thus the same argument
bounds the relative proportion of failures of $H(16m)$ in this
prime class by $4/S+o_{\theta,A}(1)$. Letting $\theta$ decrease
proves the desired assertion on predecessors.

For completeness the dyadic extension \cite[Lemma 4.3]{F} of
\cite[Lemma 3.3]{Y} gives $H(s(P-1))\Rightarrow H(4s^2P)$.
Indeed let $a=P-1$ and take two point sets $A',B'$ of size $a$
and two extra points $e,f$. On each side with the extra points take
$s$ copies of a Paley conference matrix tensored with the Walsh
matrix $W_s$, labelling by point and inner coordinate. Each omission
occurs $s^2$ times. For $J$ of order $sa$ use the commuting matrices
$U=J\otimes I_s$, $V=I_{sa}\otimes W_s$ in
$\left(\begin{smallmatrix}U&V\\V\tr&-U\tr\end{smallmatrix}\right)$.
Label column $(z,h,i)$ in either half by $(z,h+i)$ with $z$ on
its side and $h,i$ binary vectors of length $\log_2 s$.
Each top row sees its whole side and one point on the other,
and conversely for bottom rows, each pattern $s^2$ times.
These rows complement the ordinary omissions, while omissions
of $e,f$ pair oppositely across sides. Sums and differences give
$R(2sP,2s)$, which $W_{2s}$ fills.
Take $s=2^{\max(0,4-j)}$ and double as needed. The primes with
$j\ge J$ have limiting proportion $1/\ph(2^J)$, so sending $J$
to infinity proves both prime assertions.
\end{proof}

\section*{Use of AI}
AI agents directed by the author did this work. OpenAI Codex
(gpt-6.3-astra) found the argument and wrote the note. Claude Code
(Anthropic, Claude Opus 5.5) and a separate Codex session served
as independent AI referees. Both checked the cited theorems against
their sources and verified the constructions by computation.
No human expert has refereed this note.


\begin{thebibliography}{9}
\bibitem{GRH} L. Alp\"oge and Lean community contributors,
\emph{Riemann hypothesis and GRH for Dirichlet $L$-functions},
\href{https://github.com/leanprover-community/riemann-hypothesis/tree/cd181234705059a5719c24808d66945e79a23cab}{Lean development, revision cd18123},
\texttt{src/Main.lean}.
\bibitem{F} P. Farrell, \emph{Hadamard orders after Young: almost all
multiples of 64, prime targets, explicit bounds, and a formal
verification of Young's theorem}, Hexagon 2612.09452v1,
\url{https://hexagonmath.org/abs/2612.09452}.
\bibitem{M} K. Matom\"aki, M. Radziwi\l\l, X. Shao, T. Tao and
J. Ter\"av\"ainen, \emph{Higher uniformity of arithmetic functions in
short intervals II. Almost all intervals},
\href{https://arxiv.org/abs/2411.05770v2}{arXiv:2411.05770v2}.
\bibitem{T} J. Ter\"av\"ainen, \emph{Quantitative Gowers uniformity of
the primes in intervals of length $X^{5/8+\varepsilon}$},
\href{https://arxiv.org/abs/2610.03707v2}{arXiv:2610.03707v2}.
\bibitem{Y} C. Young, \emph{A Positive Lower Density of Real Hadamard
Orders}, \href{https://hexagonmath.org/pdf/2612.08633v1}{Hexagon 2612.08633v1}.
\bibitem{YS} C. Young, \emph{An Iterated Logarithm Bound for Ordinary
and Symmetric Hadamard Orders},
\href{https://hexagonmath.org/pdf/2612.06253v1}{Hexagon 2612.06253v1}.
\end{thebibliography}
\end{document}